\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm]{geometry}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A polynomial sparsity bound for Mahler measure},
  pdfauthor={Shiwei Chen},pdfsubject={Number theory}}
\newtheorem{mainthm}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\cE}{\mathcal E}
\newcommand{\cK}{\mathcal K}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\caplog}{cap}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\string:#1}}
\begin{document}

\title[A polynomial sparsity bound for Mahler measure]
  {A polynomial sparsity bound for Mahler measure}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 18, 2026}

\begin{abstract}
Let \(F\) be a Laurent polynomial with integer coefficients and
\(k\ge2\) nonzero terms, in any number of variables. We prove that if
the Mahler measure of \(F\) exceeds one, then its logarithmic Mahler
measure exceeds \(2^{-18}k^{-3}\); no restriction is placed on the
degree, the coefficients or cyclotomic factors. The main tool is a
comparison of the distributions of \(|F|\) on the torus for two
polynomials with the same coefficients whose exponents satisfy the
same short balanced relations. It is proved by cutting finite
convolution matrices into blocks, and it also gives an error of order
\((\log\rho)/\rho\) in the Boyd--Lawton limit theorem, where \(\rho\)
is the length of the shortest kernel vector, even when the limit
polynomial vanishes on the torus. We further show that a monic
polynomial \(P\in\Z[X]\) of degree \(d\) without zero or torsion roots
that divides an integral \(k\)-term polynomial of span \(N\) satisfies
\(m(P)>d/(1024Nk^2)\), and we obtain a lower bound for polynomials
that share a positive proportion of their degree with a sparse
polynomial modulo a prime. Finally, we characterize the finite
power-sum sequences realized by squarefree products of cyclotomic
polynomials, and we construct rational reciprocal polynomials showing
that a radial capacity condition, combined with integrality of the
first \(\asymp\sqrt d\) power sums, permits \(\log M(F)\asymp d^{-1/2}\).
\end{abstract}
\maketitle

\section{Introduction}

For a nonzero Laurent polynomial \(F\) in \(n\) variables let
\[
 m(F)=\int_{\T^n}\log|F(z)|\dd z,\qquad M(F)=\exp m(F),
\]
where \(\T\) is the unit circle and Haar measure has mass one.
Logarithms are natural unless a base is indicated. In one variable,
after a monomial shift, Jensen's formula gives
\(M(F)=|a|\prod_i\max(1,|\alpha_i|)\), with leading coefficient \(a\)
and roots \(\alpha_i\) counted with multiplicity. We count terms after
collecting like powers and removing zero coefficients.

How small can \(m(F)>0\) be when \(F\) has \(k\) terms? The degree may
be arbitrarily large even for a binomial. Moreover, removing factors of
measure one can increase the number of terms. For example, dividing
\(X^n-1\) by \(X-1\) produces \(n\) terms. A bound in terms of the
original support must accommodate such cancellation.

Write \(d(G)\) for the affine dimension of \(\supp G\), that is, the
rank of the lattice generated by its differences. Irreducibility of a
Laurent polynomial will mean irreducibility over \(\Q\) unless a field
is specified. We ignore monomial units when factoring.

\begin{mainthm}[Sparsity]\label{thm:gap}
Let \(F\in\Z[X_1^{\pm1},\ldots,X_n^{\pm1}]\) have \(k\ge2\) terms
and \(M(F)>1\). Then
\begin{equation}\label{eq:gap}
                     m(F)>2^{-18} k^{-3}.
\end{equation}
Suppose that \(F\), or a short-relation lift
(Section~\ref{sec:lift}), has an irreducible factor \(G\) with
\(d=d(G)\ge2\). For each integer \(1\le j\le d-1\),
\begin{equation}\label{eq:dimension}
 m(F)>2^{-17}\max\{1,\log(2k)/j\}\,k^{-1/j}.
\end{equation}
In particular \(m(F)>2^{-17}\log(2k)/k\) if \(d\ge2\), and
\(m(F)>2^{-19}\) if \(d\ge1+\log k\).
\end{mainthm}

The dimension hypothesis in \eqref{eq:dimension} concerns a single
irreducible factor and cannot be replaced by the dimension of
\(\supp F\): the polynomial \(g(X)\prod_{i=1}^r(1-Y_i)\) has the same
measure as \(g\) for every \(r\). By contrast, \eqref{eq:gap} places no
restriction on degrees, coefficients or cyclotomic factors.

Lower bounds for \(M(F)\) in terms of the number of terms go back to
Dobrowolski, Lawton and Schinzel \cite{DLS} and were sharpened by
Dobrowolski \cite{D91}. In 2006 Dobrowolski \cite[Theorem~1]{D06}
proved, in one variable, after removal of monomials and under the
noncyclotomic hypothesis, that
\[
 M(F)-1\ge
 \exp\bigl(-a\cdot3^{\lfloor(k-2)/4\rfloor} k^2\log k\bigr),
 \qquad a<0.785.
\]
Dobrowolski and Smyth \cite[Theorem~2]{DS} proved that the logarithmic
measures of integral Laurent polynomials with at most \(k\) terms, in
any number of variables, form a closed set in which \(0\) is isolated,
and they explain how the univariate gap transfers to several
variables. Since \(M-1\ge\log M\), the bound \eqref{eq:gap} replaces
the doubly exponential dependence on \(k\) in the estimate above by a
polynomial one. This comparison is only asymptotic; for small \(k\),
special arguments give much stronger bounds (see the end of
Section~\ref{sec:second}).

The proof has two steps. First we replace the support of \(F\) by one
of bounded degree that satisfies the same short relations. For this to
be useful, the resulting change in measure must be smaller than the
lower bound that the new degree permits; we control it by comparing
the full distributions of \(|F|\) on the torus, not merely their
logarithmic averages. Second, we apply Amoroso's estimate for
hypersurfaces \cite{Am} to factors of dimension at least two. When
every factor is supported on a line, the measure descends exactly to
one variable, and Voutier's explicit form \cite{Vo} of Dobrowolski's
degree estimate \cite{D79} suffices. Section~\ref{sec:second} gives a
second argument, independent of the hypersurface estimate, which
yields \(m(F)>2^{-30}k^{-3}\).

\subsection{Comparing two supports}
Let \(a_1,\ldots,a_k\) and \(b_1,\ldots,b_k\) be distinct exponents
within each of two free abelian groups of finite rank. Set
\[
 F_a=\sum_i c_i X^{a_i},\qquad F_b=\sum_i c_i Y^{b_i},\qquad
 H=\max_i|c_i|,
\]
using the same ordered list \(c_i\in\C\setminus\{0\}\) in both sums.
A vector \(u\in\Z^k\) is balanced if \(\sum_i u_i=0\). For such a vector
the positive mass is \(P(u)=\sum_i\max(u_i,0)=\norm{u}_1/2\). We say that the
supports agree to order \(L\) if
\begin{equation}\label{eq:box}
 \sum_i u_i a_i=0\quad\Longleftrightarrow\quad\sum_i u_i b_i=0
 \qquad\bigl(u\text{ balanced},\ \norm{u}_\infty\le L\bigr).
\end{equation}
This condition is unchanged by translating either support.
Let \(D_a(t)=\Pr\{|F_a|/H\le t\}\) under Haar measure, and define
\(D_b\) in the same way.

\begin{mainthm}[Distribution and specialization]\label{thm:law}
Suppose \(k\ge2\), \(R\ge1\) is an integer and the supports agree to
order \(4R\). It suffices to require the equivalence in \eqref{eq:box}
only for balanced \(u\) with \(P(u)\le4R\). Put
\(\delta=\min\{1,8(k-1)/R\}\). Then
\begin{align}
 \sup_t |D_a(t)-D_b(t)|&\le\delta,\label{eq:law}\\
 |m(F_a)-m(F_b)|&\le\cE_k(\delta),\label{eq:log}\\
 \cE_k(x)&=x\left[\log k+(k-1)
          \left(1+\log\frac{3(k-1)}x\right)\right].\notag
\end{align}
Here \(\cE_k(0)=0\). Under \eqref{eq:box} the errors are
\(O(k/L)\) and \(O(k^2\log L/L)\), respectively, for \(L\ge4\).

Let \(A\) be an integral map on the exponent lattice, let \(b_i=Aa_i\),
and let \(\rho\) be the least infinity norm of a nonzero integral
vector in \(\ker A\), with minimum \(+\infty\) for a trivial kernel.
If \(D\) is the largest coordinate range of the \(a_i\), then
\(4RD<\rho\) suffices for both bounds. In particular, for fixed support
and finite \(\rho\to\infty\),
\begin{equation}\label{eq:BL}
       |m(F_b)-m(F_a)|=O_{k,D}\bigl((\log\rho)/\rho\bigr).
\end{equation}
\end{mainthm}

The specialization problem goes back to Boyd \cite{Boyd,BoydS} and
Lawton \cite{Lawton}. Brunault, Guilloux, Mehrabdollahei and Pengo
\cite[Theorems 3.1 and 4.1]{BGMP} proved convergence for multivariable
targets, with a general error bound of order
\((\log\rho)^n\rho^{-1/(k-1)}\) for fixed support in \(n\ge2\)
variables; their Remark~4.15 explains the role of the small-value
exponent, and their Corollary~4.4 gives exponential convergence when
the polynomial has no zeros on the torus. In \eqref{eq:law} the error
is uniform in the level \(t\), however close to zero, and the
small-value exponent enters only when this error is integrated against
\(\dd t/t\).

\subsection{Sparse multiples}
The span of a univariate Laurent polynomial is the difference between
its extreme exponents. For integers \(k\ge2\) put
\[
        l_k=\ceil{\log_2(2k)},\qquad a_k^*=(1024k^2)^{-1}.
\]
We use the term torsion root for a root of unity.

\begin{mainthm}[Divisors and congruences]\label{thm:div}
Let \(P\in\Z[X]\) be monic of degree \(d>0\), with no zero or torsion
roots.
\begin{enumerate}
\item If \(P\) divides an integral \(k\)-term polynomial of span \(N>0\),
then
\[
 m(P)>\frac{d}{1024Nk^2}.
\]
\item Fix \(s\ge2\) integral, \(C>0\) and \(0<\delta\le1\).
Suppose that for some prime \(p\) there is an \(A\in\F_p[X]\) with
at most \(s\) terms, \(A(0)\ne0\), and
\[
 0<N=\deg A\le Cd,\qquad \deg\gcd(\overline P,A)\ge\delta d .
\]
Then \(m(P)>c(s,\delta,C)>0\). Multiplicities count in the gcd.
Both \(p\) and \(A\) may vary with \(P\).
\end{enumerate}
\end{mainthm}

Assertion~(i) should be compared with the bound
\(M(P)-1\ge0.31d/(k!\,N)\) of Dobrowolski \cite[Lemma~1]{D06}; the
dependence on \(k\) is now polynomial. Dobrowolski also asked for the
minimum number of terms of an integral polynomial vanishing at a given
algebraic integer, with and without the requirement that the Mahler
measures agree \cite[\S7, p.~230]{D06}. For nonzero algebraic integers
that are not roots of unity, Theorem~\ref{thm:gap} bounds the
equal-measure minimum from below, while Theorem~\ref{thm:div} treats
arbitrary multiples at the cost of retaining the span.
Assertion~(ii) gives a uniform gap, conditional on the existence of a
sparse test modulo a prime; the constant is made explicit in
Section~\ref{sec:mod}. The test need only detect part of the quotient
algebra, and no lift to an integral multiple is assumed. Whether a
test with absolute parameters must exist along every sequence of such
polynomials with \(m(P)\to0\) remains open.

\subsection{Traces and capacity}
Let \(s_j(P)\) be the sum of the \(j\)-th powers of all roots, with
\(s_0(P)=\deg P\). A trace criterion for the modular hypothesis will
lead us to ask what can be deduced from an initial segment of these
sums. For a monic polynomial put
\[
        \cK(P)=\bigcup_{P(z)=0}\bigl([0,z^2]\cup[0,z^4]\bigr),
\]
where the intervals denote straight segments in \(\C\), and write
\(\caplog\) for logarithmic capacity. The two powers here arise
together in Dimitrov's proof of the Schinzel--Zassenhaus
conjecture \cite{Dim}.

\begin{mainthm}[Trace completion and a rational example]\label{thm:traces}
Let \(s_1,\ldots,s_w\) be integers. Every sufficiently large even degree
admits a monic squarefree product of cyclotomic polynomials without real
roots having these first \(w\) power sums if and only if
\begin{equation}\label{eq:dold}
        j\ \bigm|\ \sum_{e\mid j}\mu(j/e)s_e\qquad(1\le j\le w),
\end{equation}
where \(\mu\) is the M\"obius function.

For every integer \(t\ge4\), set \(w=\lfloor t/2\rfloor\) and
\(d=4096t^2+2w+2\). There is a monic reciprocal \(F\in\Q[X]\) of
degree \(d\) with simple, nontorsion roots, all on the unit circle
except for \(\beta=1+1/t\) and \(\beta^{-1}\), such that
\[
 M(F)=\beta,\qquad s_1(F)=\cdots=s_w(F)=0,\qquad
 s_{w+1}(F)\notin\Z,\qquad \caplog\cK(F)>1 .
\]
Conversely, let \(F\in\C[X]\) be monic of degree \(d\ge4\), with all
roots on the unit circle except a pair \(\beta,\beta^{-1}\) with
\(\beta>1\). If \(\caplog\cK(F)\ge1\), then \(\log\beta>1/(5\sqrt d)\).
\end{mainthm}

In this example both the length \(w\) of the integral trace prefix and
\(1/\log M(F)\) are of order \(\sqrt d\), and the final assertion shows
that the capacity condition alone excludes any smaller scale. Thus,
once integrality of the polynomial itself is dropped, the capacity
condition and a growing integral trace prefix are compatible with
\(\log M(F)\asymp d^{-1/2}\). An absolute gap independent of \(k\)
remains open, both for Lehmer's problem and for Salem numbers.

\section{Distribution of the modulus}\label{sec:law}

The following elementary estimate controls both the boundary of a
convolution matrix and the number of columns lost later in the proof
of Theorem~\ref{thm:div}. In additive notation \(nE\) is an \(n\)-fold
sumset, with \(0E=\{0\}\).

\begin{lemma}\label{lem:growth}
For a list \(E\) of \(k\) elements of an abelian group, a finite
nonempty set \(D\) in that group and \(n\ge1\),
\[
               n|nE+D|\le(n+k-1)|(n-1)E+D|.
\]
\end{lemma}
\begin{proof}
Order \(D\). Represent each sum by the lexicographically least pair
\((v,d)\) consisting of a multiplicity vector for the labels of \(E\)
and an element of \(D\). For \(v_i>0\), deleting a copy of label \(i\)
again gives the least representative of the resulting sum. Indeed,
adding this copy back preserves the order. Give the deletion weight
\(v_i\). Each sum sends weight \(n\), and a representative with
multiplicities \(w\) receives at most \(w_i+1\) from label \(i\), since
the predecessor and label determine the source. Sum over all labels.
\end{proof}

\subsection{A finite comparison}
Take labelled lists \(E=(a_i)\), \(E'=(b_i)\) in finite abelian
groups, possibly of different orders. For weights \(w_{ij}\) in a
field define a matrix indexed by the first group by
\[
        T_{xy}=\sum_{a_j-a_i=y-x} w_{ij}.
\]
Define \(T'\) by the same weights on \(E'\). Repeated displacements
are thus counted with all their weights. Write
\(S=E-E\), \(B_j=jS\). The argument below adapts the finite-rank
comparison familiar from the theory of the integrated density of states
\cite[Appendix]{LSV}; the new point is that it compares two different
groups whose labelled balls agree up to a prescribed radius.

\begin{lemma}\label{lem:blocks}
Suppose the two lists have the same balanced relations of positive
mass at most \(4R\), with \(R\ge1\) integral. The nullities divided by
the respective group orders differ by at most
\begin{equation}\label{eq:boundary}
 \eps=\min\left\{1,2\left(1-\frac{|B_{R-1}|}{|B_{R+1}|}\right)\right\}
 \le\min\{1,8(k-1)/R\}.
\end{equation}
For Hermitian matrices over \(\C\) this also bounds the difference
of the proportions of eigenvalues in \((-\infty,t]\) for every real
\(t\).
\end{lemma}

\begin{proof}
Assign distinct priorities to all sites by a uniform random
permutation. Each site \(x\) chooses the site \(c(x)\) of least
priority in \(x+B_R\). Form \(T_0\) by setting \(T_{xy}\) to zero
whenever \(c(x)\ne c(y)\). For \(s\in S\),
\[
     x+B_{R-1}\subseteq x+s+B_R\subseteq x+B_{R+1}.
\]
If the least priority in the outer set occurs in the inner set, all
these choices coincide, including the choice at \(x\). Row \(x\)
therefore stays intact. The expected fraction of changed rows is at
most \(1-|B_{R-1}|/|B_{R+1}|\).

The rank of \(T-T_0\) is at most the number of rows actually changed.
This bounds the difference of the nullities. In the Hermitian case
intersect the spectral subspace for \(T\) below or at \(t\) with
\(\ker(T-T_0)\). Its dimension drops by at most this rank and the
form \(T_0-tI\) is nonpositive on the intersection. The variational
principle and the same argument in reverse give the rank bound,
including at eigenvalues.

Denote either unnormalized count by \(f\). Put
\(D_y=\{x:c(x)=y\}\) and give empty blocks count zero. If the group
has order \(h\), additivity and translation invariance give
\[
 \frac1h\E f(T_0)=\frac1h\sum_y\E f(T[D_y])=\E f(T[D_0]).
\]
In particular the block on the right is indexed by a specified
\emph{center}. Its size need not have the law of the size of the block
containing a specified site.

Every site of \(D_0\) lies in \(B_R\) and its membership is decided by
the relative priorities in \(B_{2R}\). Represent a site of \(B_j\) by
a difference of two words of length \(j\) in the labels, padding with
equal labels as needed. Equality of two such representations in
\(B_{2R}\) tests a balanced relation of mass at most \(4R\). Matching
words therefore identifies the two \(B_{2R}\)'s, their smaller balls
and the sets \(x+B_R\) for \(x\in B_R\). A test
\(y-x=a_j-a_i\) inside \(B_R\) costs at most \(2R+1\) in mass. Thus
all entries agree under this identification. The relative order is
uniform on either ball, so the two expected counts at center zero
coincide. Paying for both cuts gives the first bound in
\eqref{eq:boundary}.

Apply Lemma~\ref{lem:growth} to the positive and negative halves of
\(B_j=jE-jE\) in turn. We obtain
\[
 \frac{|B_j|}{|B_{j-1}|}\le\left(\frac{j+k-1}{j}\right)^2,\qquad
 \frac{|B_{R-1}|}{|B_{R+1}|}\ge
 \left(1+\frac{k-1}{R}\right)^{-4}\ge1-\frac{4(k-1)}R .
\]
This gives the remaining inequality.
\end{proof}

\subsection{Passage to the torus}
Reduce the exponent lattices modulo an integer tending to infinity.
There are only finitely many relations to test at fixed \(R\), so all
the required equalities and inequalities stabilize. Use
\(w_{ij}=\overline c_i c_j\) in Lemma~\ref{lem:blocks}. Fourier
diagonalization gives the values of \(|F_a|^2\) and \(|F_b|^2\) on
the respective grids. For \(t\ge0\) take the threshold \(H^2t^2\).
The grid laws converge weakly to the Haar laws by Riemann sums for
continuous functions. Pass to common continuity points of the
distribution functions and then to all points by right continuity.
This proves \eqref{eq:law}. Note that we never take logarithms on the
finite grids, where a single zero of \(F\) would make the logarithmic
average meaningless.

\begin{lemma}\label{lem:small}
For \(V=|F_a|/H\) and \(t\ge0\),
\[
                   \Pr(V\le t)\le3(k-1)t^{1/(k-1)} .
\]
\end{lemma}
\begin{proof}
Choose an integral direction separating the exponents, by avoiding
finitely many proper hyperplanes. Averaging over translates of its
circle reduces the assertion to one variable, since each translated
polynomial has the same coefficient moduli. We use the reversal
argument of Dobrowolski \cite[Theorem~1.1]{D17}.

Shift the exponents to have minimum zero and maximum \(n\), and
normalize \(H=1\). Reversing the coefficients preserves the modulus
law, so we may put a coefficient of modulus one at an exponent at
least \(n/2\). With \(f(\theta)=F_a(e^{i\theta})\) in this normalization,
\(g=f'/(in)\) has \(k-1\) terms and coefficient maximum at least \(1/2\).
On \(B=\{\theta:|f(\theta)|\le t\}\) one has
\(\int_B |f'(\theta)|\dd\theta\le8nt\).
Indeed each nonconstant real coordinate has at most \(2n\) preimages
per level. Integrate on its monotonicity intervals over levels in
\([-t,t]\) and add the bounds for both coordinates.

Take \(t>0\) and \(u=t^{(k-2)/(k-1)}/2\). The normalized measure of
\(B\cap\{|g|\ge u\}\) is at most \(4t/(\pi u)<3t^{1/(k-1)}\).
For \(k=2\) the strict remainder \(|g|<u\) is empty. Otherwise its
measure is at most \(3(k-2)(2u)^{1/(k-2)}\) by induction. Adding gives
the claim, and \(t=0\) follows by a limit.
\end{proof}

\begin{proof}[Proof of the remaining assertions of Theorem~\ref{thm:law}]
Since \(V\le k\), Tonelli's theorem gives
\[
   \E\log V=\log k-\int_0^k D_a(t)\,\frac{\dd t}{t}.
\]
The integral is finite by Lemma~\ref{lem:small}. On \((0,1)\) the
absolute difference of the two integrands, apart from \(1/t\), is
bounded by \(\min\{\delta,3(k-1)t^{1/(k-1)}\}\). Split at
\(t_0=(\delta/(3(k-1)))^{k-1}\). The first part contributes at most
\((k-1)\delta\), the second at most \(\delta\log(1/t_0)\). On
\([1,k]\) the cost is at most \(\delta\log k\). The common
\(\log H\) cancels, proving \eqref{eq:log}. In fact the same formula
works for any upper bound in \([0,1]\) for the distribution error.
Taking \(R=\lfloor L/4\rfloor\) gives the stated orders. When this
makes \(\delta=1\), use \(L\le 32k+4\) and the decrease of
\((\log L)/L\) for \(L\ge4\).

For a monomial substitution translate each original coordinate into
\([0,D]\). For balanced \(u\),
\[
                 \left\|\sum_i u_i a_i\right\|_\infty\le D P(u).
\]
Thus \(4RD<\rho\) preserves every required word comparison, including
distinctness of the exponents. For finite \(\rho\) use
\(R=\lfloor(\rho-1)/(4D)\rfloor\) once positive. A trivial kernel
gives equality by taking \(R\to\infty\).
\end{proof}

The following example shows why we measure relations by their positive
mass rather than by their coordinate bound. On the ordered
square \((0,0),(1,0),(0,1),(1,1)\) take \(A(x,y)=x+5y\).
Here \(D=1\), \(\rho=5\), and \(R=1\) works. The balanced row
\((-1,2,-4,3)\) gives \((5,-1)\) before projection and zero afterwards.
Its mass is five although its infinity norm is four. Also, the exponent
in Lemma~\ref{lem:small} cannot be replaced by a positive absolute
constant. For \((1-X)^{k-1}\) the sublevel arc at \(1\) has length
comparable to \(t^{1/(k-1)}\) at fixed \(k\). Multiplication by \(X-2\)
keeps the order of that zero and adds a nontorsion root.

\section{The short-relation lift}\label{sec:lift}

We now take integral coefficients. Fix
\begin{equation}\label{eq:parameters}
 \ell=\log(2k),\quad R=(2k)^{24},\quad L=4R,\quad
 U=(8kL)^k,\quad \delta=8(k-1)/R .
\end{equation}
Then \(1<\ell\le k\), \(32k\le(2k)^4\) and \(\log U\le28k\ell\).
As \(\log(3(k-1)/\delta)=\log(3R/8)<24\ell\), we have
\begin{equation}\label{eq:budget}
 \cE_k(\delta)<\frac{8k}{R}\bigl(\ell+k(1+24\ell)\bigr)
 \le\frac{208k^3}{R}<2^{-34}k^{-3}.
\end{equation}
The last step reduces to \(208\cdot2^{10}<k^{18}\), already true
at \(k=2\).

\subsection{Construction}
Form a matrix whose rows are a rational basis chosen from all true
balanced relations of norm at most \(L\) in \eqref{eq:box} for \(a\).
Choose a matrix \(V\) of integers whose columns form a
\(\Q\)-basis of the nullspace. Fix a nonsingular maximal minor, set
one free variable at a time to its determinant and the others to zero,
and solve for the pivot variables. Cramer's rule bounds all entries by
\((kL)^k\). Use the identity matrix when there are no rows.
Let \(v_i\) be the rows of \(V\) and \(r\) its number of columns.
Each original exponent coordinate is in the nullspace. Clearing
denominators gives an integral linear map \(\pi:\Z^r\to\Z^n\) and
an integer \(h>0\) with
\[
                          \pi(v_i)=h a_i.
\]
Consequently the \(v_i\) are distinct. Translate by \(w\) to make the
minimum of each coordinate zero, and define the \emph{short-relation lift}
\[
                     B(Z)=\sum_i c_i Z^{v_i+w}.
\]
Its total degree is at most \(2k(kL)^k\le U\). True short relations
hold on the lift by construction. Conversely every balanced relation
on the lift descends under \(\pi\). Thus
\begin{equation}\label{eq:lift}
 \pi_*B=X^{\pi(w)}F(X^h),\qquad |m(B)-m(F)|<2^{-34}k^{-3},
\end{equation}
where a subscript \(*\) acts on exponents and \(X^h\) denotes
coordinatewise powering. The last assertion follows from
Theorem~\ref{thm:law} and \eqref{eq:budget}. The construction also
works for arbitrary integers \(L\ge1\) with \(U=(8kL)^k\), with the
error changed accordingly.

\subsection{The degree estimate}
We record precisely the arithmetic input used in both proofs. For
a primitive irreducible integral polynomial \(g\) of degree \(D\ge2\)
with a nonzero nontorsion root, Voutier \cite[Theorem and
Corollary~2]{Vo} gives
\begin{equation}\label{eq:vo}
 m(g)>\max\left\{\frac{2}{\log^3(3D)},
      \frac14\left(\frac{\log\log D}{\log D}\right)^3\right\}.
\end{equation}
The quantity bounded here is degree times absolute logarithmic height,
including the leading coefficient in the Mahler measure. In degree one
the maximum of the two absolute coefficients is at least two.

If \(C\ge2\) and \(\log D\le X=Ck\ell\), these estimates give
\begin{equation}\label{eq:compressed}
                         m(g)>\frac1{4C^3k^3}.
\end{equation}
Indeed for \(2\le D\le80\) one obtains \(m(g)>1/108\).
For \(D\ge81\) use the decrease of \((\log x)/x\) for \(x>e\)
and \(\log X\ge\ell\).

\subsection{Geometric factors}
For a Laurent polynomial \(G\), write \(W(G)\) for the rational span
of its support differences. In each real direction the top face of
a product is the product of the top faces, since the Laurent ring
is a domain. The same holds at the bottom, so all widths add. By
considering the directions of width zero we get
\begin{equation}\label{eq:widths}
                        W(GH)=W(G)+W(H).
\end{equation}
In particular each factor of \(B\) has dimension at most \(k-1\)
and all its coordinate widths are at most \(U\).

\begin{lemma}\label{lem:lattice}
Let \(G\) be irreducible over \(\Q\) with \(d(G)=d\ge1\).
Project its support to \(d\) coordinate axes so that the projection
is injective on \(W(G)\). The projection preserves \(m(G)\) and
every geometric irreducible factor of the projected polynomial has
dimension \(d\). Likewise all geometric factors of \(G(X^h)\),
\(h\ge1\), have dimension \(d\).
\end{lemma}
\begin{proof}
A coordinate minor gives such a projection. All balanced relations
agree in both directions and all coefficients are unchanged. Apply
Theorem~\ref{thm:law} at arbitrarily large radii, or use the induced
map on Haar characters, to get equality of measures.

Choose a supported exponent as origin. The shifted support generates
a lattice \(\Lambda\) of rank \(d\), and the shifted equation remains
irreducible in \(\Q[\Lambda]\). Indeed a nonunit with two or more terms
would remain a nonunit in the ambient Laurent ring. The projection
identifies \(\Lambda\) with a finite-index sublattice of \(\Z^d\).

Normalize a Laurent factor by translating its lexicographically least
exponent to zero and making that coefficient one. This normalization
respects products. Over \(\overline{\Q}[\Lambda]\) the irreducible
factors form one Galois orbit, since an orbit product would otherwise
give a proper rational factor. They have identical supports, hence
dimension \(d\) by \eqref{eq:widths}.

For clarity, let \(\Lambda\subseteq\Gamma\) be any finite-index
inclusion. On \(\overline{\Q}[\Gamma]\) the characters of
\(\Gamma/\Lambda\) act by multiplying each monomial by its character
value. The invariant ring is exactly \(\overline{\Q}[\Lambda]\).
For an irreducible equation downstairs the normalized factors upstairs
are permuted by these twists. The product over one orbit and the
complementary product, retaining any remaining multiplicities, are
both invariant. The complement must be a unit by irreducibility
downstairs. Thus the factors have identical supports, and again
\eqref{eq:widths} preserves dimension. This proves the projection
assertion. For powering, apply the Galois argument in the original
ambient lattice and the twist argument to
\(h\Z^n\subseteq\Z^n\).
\end{proof}

\begin{lemma}\label{lem:height}
Let \(G\) be a primitive integral irreducible factor of \(B\) with
\(d=d(G)\ge2\). For every prime \(p\),
\begin{equation}\label{eq:amoroso}
 m(G)\ge\frac{\log p}{7p}
     -\frac{d^2\log p}{p^d}-\frac{d\log(d^2U)}{2p^d}.
\end{equation}
\end{lemma}
\begin{proof}
Let \(J\) be the projection from Lemma~\ref{lem:lattice}. It is
primitive integral since no coefficients were combined. Take a
geometric factor \(H_0\) of \(J\) and a number field \(K\) defining
all the factors. For an equation \(H\) over \(K\) use the global
height of \cite[Section~2.1]{Am},
\[
 \widehat h(H)=
 \frac1{[K:\Q]}\left(
 \sum_{\sigma:K\hookrightarrow\C}m(\sigma H)
 +\sum_{v\nmid\infty}[K_v:\Q_{p_v}]
       \log\max_\alpha |H_\alpha|_v\right),
\]
where \(H_\alpha\) are its coefficients and \(|p_v|_v=p_v^{-1}\).
This expression is invariant under multiplication by a scalar by
the product formula. It is additive on products by the Gauss norm
identity at finite places and additivity of the logarithm at infinity.
It is nonnegative, as is seen by making the lexicographically least
coefficient one and applying Jensen's formula successively in each
variable. At every finite place the normalized maximum is at least
one. In particular, writing \(J\) up to a scalar and monomial as
\(\prod_\nu H_\nu^{e_\nu}\), we have
\[
 m(G)=m(J)=\widehat h(J)
          =\sum_\nu e_\nu\widehat h(H_\nu)\ge\widehat h(H_0).
\]
Here primitivity gives the second equality. Working with global
heights avoids comparing the Mahler measures of different embeddings
of a factor, which need not be equal.

A torus translation stabilizing the hypersurface of \(H_0\) takes
its equation to a Laurent associate. The monomial part of the associate
must be constant because a finite nonempty support has no nonzero
translation symmetry. The stabilizer is therefore cut out by the
characters of the support differences. Its codimension is \(d\) by
Lemma~\ref{lem:lattice}. After removal of monomials all partial degrees
are at most \(U\) by width additivity. Apply Amoroso
\cite[Proposition~3.3, (3.9), and Remark~3.6]{Am} to this geometrically
irreducible hypersurface with ambient dimension and stabilizer
codimension both \(d\). Formula (3.9) there holds for every prime,
including when the stabilizer is disconnected. It gives
\eqref{eq:amoroso}.
\end{proof}

\subsection{The dimension estimate}
Factor \(B\) into content, monomials and primitive integral factors.
All have nonnegative logarithmic measure by iterated Jensen. Suppose
one factor \(G\) has dimension \(d\ge2\), and fix \(1\le j\le d-1\).
Bertrand's postulate applied to \(\lfloor2048 k^{1/j}\rfloor\)
gives a prime with
\[
                      2048 k^{1/j}<p<4096 k^{1/j}.
\]
We have \(\log(d^2 U)\le32k\ell\), \(j\log p>\ell\) and
\(p^j>2048^j k\). Since \(d^2/p^{d-1}\) and \(d/p^{d-1}\) decrease
with integral \(d\ge2\), the sum of the two losses in
\eqref{eq:amoroso}, divided by \((\log p)/p\), is at most
\[
 \frac{(j+1)^2+16kj(j+1)}{p^j}
 \le\frac{(j+1)(17j+1)}{2048^j}\le\frac{36}{2048}<\frac1{14}.
\]
The last fraction depending on \(j\) decreases, since its numerator
grows by a factor less than four at each step. Consequently
\[
        m(B)\ge m(G)\ge\frac{\log p}{14p}>
        2^{-16}\max\{1,\ell/j\}\,k^{-1/j}.
\]
Subtracting \eqref{eq:budget} gives \eqref{eq:dimension}.

If instead we start with an irreducible factor of \(F\) of dimension
\(d\), take a geometric factor of its pullback by \(X\mapsto X^h\).
It still has dimension \(d\) by Lemma~\ref{lem:lattice}. By
\eqref{eq:lift} and unique factorization it divides the specialization
of some rational lift factor. No such specialization is identically
zero. Linear images of supports, subsequent cancellations and passage
to a divisor cannot increase dimension, the last assertion by
\eqref{eq:widths}. Thus some lift factor has dimension at least \(d\).
Taking \(j=1\) proves the first special case, and taking \(j=d-1\)
when \(d-1\ge\log k\) gives the other since \(k^{1/j}\le e<4\).

\subsection{Descent along edges}
Suppose all nonmonomial factors of \(B\) are supported on lines.
Each is a monomial times \(g(Z^w)\) with \(w\) a primitive direction
and \(g\in\Z[X]\) primitive with nonzero constant coefficient.
Its degree is at most \(U\), since some coordinate of \(w\) has
absolute value at least one.

Group the factors by parallel direction. For a fixed \(w\) choose a
real functional perpendicular to \(w\) but to no other direction in
the grouping. Its top face consists of the whole parallel subproduct
times a scalar monomial, since every other factor contributes a single
term. If all directions are parallel take the whole segment. The
endpoints are distinct labels of \(B\), so \(\pi(w)\ne0\) by
\eqref{eq:lift}. Every nonzero character takes Haar measure to Haar
measure on the circle. Additivity now gives
\[
                     m(F)=m(\pi_*B)=m(B)
\]
even if several directions become parallel under \(\pi\).

Nonunit content costs at least \(\log2\). Otherwise \(m(F)>0\)
requires a positive-measure line factor. It contains a primitive
irreducible factor with a nonzero nontorsion root, since a primitive
irreducible polynomial with only torsion roots is cyclotomic up to sign. Its degree is at
most \(U\), so \eqref{eq:compressed} with \(C=32\) yields
\(m(B)>2^{-17}k^{-3}\). Together with the preceding subsection this
proves Theorem~\ref{thm:gap}.

\begin{corollary}\label{cor:residual}
If \(0<m(F)<2^{-17}\log(2k)/k\), there is a primitive univariate
polynomial \(g\) with \(s\le k\) terms and \(0<m(g)\le m(F)\)
whose balanced relations of norm at most \(4(2s)^{24}\) have rank
\(s-2\). After dividing its exponent differences by their gcd, its
span is at most \((2s)^{28s}\).
\end{corollary}
\begin{proof}
A parallel subproduct of positive measure in the preceding argument
has at most \(k\) terms, strictly fewer if its face is proper. Take its
univariate equation. Since \(\log(2s)/s\) decreases for \(s\ge2\),
the same dimension exclusion applies anew. Repeat while the lift has
dimension greater than one. Each such step strictly decreases the
number of terms. For a line lift take the univariate coordinate on
the line. The rows of \(V\) span \(\Q^r\), and some linear functional
takes value one on every row since the all-ones column belongs to
the kernel. Their affine dimension
is therefore \(r-1\). Thus \(r=2\), giving the asserted rank. On a
line the primitive step coordinates have span at most \(U\) for the
current term count. The descent changes differences by a common
nonzero scale, removed by gcd normalization. Finally use
\(U\le(2s)^{28s}\).
\end{proof}

There is a constraint on improving the degree estimate through the
choice of an integral model alone. The \(k\) labels
\(0,1,q,\ldots,q^{k-2}\), with \(q=L\ge2\), satisfy successive
balanced relations with coefficients \(1,-q,q-1\). In every integral
realization preserving those relations the last difference from the
initial label is \(q^{k-2}\) times the first. Distinctness forces span
at least \(q^{k-2}\) in some coordinate. This observation concerns
realizations of the support alone.

\section{A second proof via univariate specialization}\label{sec:second}

We now give an independent arithmetic proof of the exponent three. A
generic univariate specialization is of little use here, because
\eqref{eq:vo} requires control of the degree. The point is to retain a
nontorsion root in a specialization of controlled degree, even when
most roots of the input are roots of unity. Power substitutions that
detect torsion also appear in the work of Beukers and Smyth \cite{BS}.

\begin{lemma}\label{lem:survival}
Suppose \(F_a\) is univariate with integer coefficients and has a
nonzero nontorsion root. Let \(L\ge1\) be an integer and
\(U=(8kL)^k\ge2^{16}\). There is an ordinary polynomial \(F_b\) of
degree at most \(U^{14}\) with the same labelled coefficients,
satisfying \eqref{eq:box} and having a nonzero nontorsion root.
\end{lemma}
\begin{proof}
Use the lift \(B\) for this \(L\). The specialization in
\eqref{eq:lift} has a nonzero nontorsion root \(\xi\), so some
rational irreducible factor \(G\) of \(B\) specializes to a polynomial
vanishing there. None specializes identically to zero. Choose a
variable \(Y\) in which \(G\) has positive degree and denote the
others collectively by \(Z\). Both extreme coefficients in \(Y\)
are nonzero since \(G\) is not a variable. For primes \(p\le U\) set
\[
              R_p(Z)=\Res_Y(G(Z,Y),G(Z^p,Y^p)).
\]
If \(R_p\) vanished identically, we would have
\(G\mid G(Z^p,Y^p)\) by primitivity in \(Y\) and Gauss's lemma.
The original specialization of \(G\) would then vanish at
\(\xi,\xi^p,\xi^{p^2},\ldots\), an impossibility. The two blocks of
the Sylvester determinant have at most \(pU,U\) rows of entry degrees
at most \(U,pU\), respectively. Hence \(\deg R_p\le2pU^2\).

Write \(uV=(u',u_Y)\), placing the \(Y\) coordinate last.
Choose \(v\in\{1,\ldots,U^5\}^{r-1}\) such that
\begin{enumerate}
\item all \(R_p\) and both extreme coefficients of \(G\) are nonzero
at \(Z=2^v\), componentwise,
\item \(u'\cdot v\ne0\) for all balanced \(u\) in the box of
\eqref{eq:box} with \(u\cdot a\ne0\) and \(u_Y=0\).
\end{enumerate}
A nonzero polynomial of degree \(D\) vanishes on at most a fraction
\(D/H\) of a product grid with \(H\) distinct choices in each
coordinate, by induction using the leading coefficient in the last
variable. The first condition excludes a fraction at most
\((2U^4+2U)/U^5\) on the grid of powers of two. The second excludes
at most \((2L+1)^k/U^5\le U/U^5\) on the grid of exponents, since
\(uV\ne0\). The sum is less than one. In zero remaining variables
there are only nonzero constants and no hyperplanes.

Choose an integer \(n\in[U^{12},2U^{12}]\) avoiding the at most
\(U\) further exclusions \(u'\cdot v+u_Y n=0\) from false short
relations with \(u_Y\ne0\). Then
\[
                 F_b(X)=B(X^v,X^n)
\]
satisfies \eqref{eq:box}, has distinct exponents and degree at most
\(2U^{13}\le U^{14}\). In \(G(X^v,X^n)\) the \(Y\)-levels are
separated by \(n\), their coefficient polynomials have degree at most
\(U^6\), and the two extreme ones survive by evaluation at \(X=2\).
Its span is at least \(n-U^6\).

Every nonzero root of \(F_b\) has multiplicity at most \(k-1\).
Otherwise applying \((X\,d/dX)^j\) for \(0\le j<k\) gives a
nontrivial null vector for the Vandermonde matrix on the exponents.
Hence \(G(X^v,X^n)\) has at least \((n-U^6)/(k-1)\) distinct
nonzero roots.

For a torsion root of order \(q\) we have \(\varphi(q)\le U^{14}\),
so \(q\le2U^{28}\) by \(\varphi(q)^2\ge q/2\), checked on prime
powers. Some prime \(p\le U\) does not divide \(q\). Indeed the central
binomial coefficient \(\binom{U}{\lfloor U/2\rfloor}\) divides
\(\operatorname{lcm}(1,\ldots,U)\), since each prime power contributes
at most one to its factorial valuation sum. It is at least
\(2^U/(U+1)\), and the lcm is at most
\((\prod_{p\le U}p)^{\log_2 U}\). Thus
\[
       \log_2\prod_{p\le U}p\ge\frac{U}{2\log_2 U}
                       > 1+28\log_2 U.
\]
For the last inequality use monotonicity of \(U/(\log_2 U)^2\)
from \(2^{16}\) onwards and check the left endpoint.

For such a prime, a torsion root \(\zeta\) and \(\zeta^p\) are
conjugate. Thus \(R_p(X^v)\) vanishes at \(\zeta\). These polynomials
are nonzero by the grid choice and their degree sum is at most
\(2U^9<(U^{12}-U^6)/(k-1)\). They cannot account for every nonzero
root of the specialized factor.
\end{proof}

\begin{proposition}\label{prop:second}
Under the hypotheses of Theorem~\ref{thm:gap},
\(m(F)>2^{-30}k^{-3}\) follows without the hypersurface bound.
\end{proposition}
\begin{proof}
First take one variable. If all nonzero roots are torsion, positive
measure requires a leading coefficient of absolute value at least two.
Otherwise apply Lemma~\ref{lem:survival} with \eqref{eq:parameters}.
A primitive factor carrying the surviving root has log degree at most
\(14\log U\le512 k\ell\). By \eqref{eq:compressed} and nonnegativity
for the other integral factors, \(m(F_b)>2^{-29}k^{-3}\).
The comparison error in \eqref{eq:budget} leaves
\[
             m(F)>(2^{-29}-2^{-34})k^{-3}>2^{-30}k^{-3}.
\]
For several variables specialize along \((1,t,\ldots,t^{n-1})\)
as integers \(t\to\infty\). Every fixed finite set of relations
eventually agrees, since a nonzero polynomial in \(t\) has finitely
many roots. Theorem~\ref{thm:law} gives convergence and eventually
the measures are positive in logarithmic scale. Pass to the limit
using the uniform margin in the preceding display.
\end{proof}

\subsection{Small supports}
For comparison let \(b(k)\) be the infimum of positive logarithmic
measures for integral polynomials with at most \(k\) terms in any
finite rank. The binomial formula gives \(b(2)=\log2\), and
\(b(3)=\log\theta\), where \(\theta>1\) is the real root of
\(X^3-X-1\). We recall the argument, also recorded with the
height-one four-term case and five-term examples by Hughes
\cite{Hughes}.

After specialization it suffices to exclude \(1<M<\theta\) in one
variable. Both endpoint coefficients have modulus at most \(M\).
A polynomial in this range is therefore a monic unit after a shift
and change of sign. Smyth's theorem \cite{Sm} forces each irreducible
factor to be reciprocal up to sign. A trinomial must then have the form
\(X^{2r}+aX^r+1\). For \(|a|\le2\) it has measure one, and otherwise
its measure is at least \((3+\sqrt5)/2\). The cubic attaining the bound
has two conjugate roots of modulus \(\theta^{-1/2}\), since both
critical values are negative. Its product with \(1-X\) is
\(-X^4+X^3+X^2-1\), of the same measure. A four-term
polynomial of height one reciprocal up to sign factors, up to a signed
monomial, as \((1+\epsilon X^a)(1+\eta X^b)\) with
\(\epsilon,\eta\in\{1,-1\}\). Dobrowolski's Proposition~2 \cite{D06}
applies to monic quadrinomials of arbitrary inner height, hence the
same specialization argument gives \(b(4)=\log\theta\).

The degree-ten polynomial
\[
       H_{10}=X^{10}+X^9-X^7-X^6-X^5-X^4-X^3+X+1
\]
satisfies
\begin{equation}\label{eq:five}
       (X^2-X+1)H_{10}=X^{12}-X^7-X^6-X^5+1 ,
\end{equation}
an identity also given by McKee and Smyth \cite[Theorem~1]{MS}.
Indeed, setting \(Y=X+X^{-1}\) gives
\(X^{-5}H_{10}=Y^5+Y^4-5Y^3-5Y^2+4Y+3\).
The signs at \(-2,-3/2,-1,0,2,3\) alternate. This locates four
roots in \((-2,2)\) and one above two. The sole exterior root
\(\lambda\) of \(H_{10}\) lies between \(1176/1000\) and \(1177/1000\)
by substitution. Hence \(b(k)\le\log\lambda\) for \(k\ge5\).

A single real root close to \(1\) carries little information about
the measure.
The positive root of \(X^n-X-1\) tends to one, but by
Theorem~\ref{thm:law} the logarithmic measures tend to
\(m(Y-X-1)=\int_{\T}\log^+|1+z|\dd z>0\). Here
\(\log^+x=\log\max(1,x)\). The infimum of exponents \(a\) for
which \(b(k)\gg k^{-a}\) lies in \([0,3]\). Attainment at zero
is equivalent by specialization to the univariate Lehmer gap.

\section{Divisors of sparse polynomials}\label{sec:gram}

Let \(\alpha\) be a nonzero nontorsion algebraic integer of degree
\(d\) with minimal polynomial \(P\), conjugates \(z_i\), and height
\(h=m(P)/d\). For every positive integer \(b\) the number \(\beta=\alpha^b\) has height
\(h_\beta=bh\). If its distinct conjugates are \(y_1,\ldots,y_r\),
each occurs \(d/r\) times among the \(z_i^b\), by counting extensions
of embeddings. In particular \(r\) can depend on \(b\).

The next lemma is an elementary first-moment estimate. Quantitative
equidistribution results of this kind are known in great generality;
see D'Andrea, Narv\'aez-Clauss and Sombra \cite[Theorem~1.2]{DNS}. We
need explicit constants and the dependence on the degree after passing
to a power, so we include a short proof.

\begin{lemma}\label{lem:fold}
Set \(w(y)=y/\max(1,|y|)^2\). For \(r\ge2\),
\begin{equation}\label{eq:fold}
     \left|\frac1r\sum_i w(y_i)\right|^2
             \le\frac{2(1+\log r)}r+4h_\beta.
\end{equation}
\end{lemma}
\begin{proof}
Write \(L_i=\max(1,|y_i|)\) and \(w_i=w(y_i)\). Then
\[
        \frac{|y_i-y_j|}{L_iL_j}
                    \le|1-\overline w_i w_j|.
\]
For points on opposite sides of the circle there is equality.
For two points inside, square and use
\((1-|y_i|^2)(1-|y_j|^2)\ge0\). For two exterior points first invert
in the circle. For \(|z|\le1\) and \(0<\rho<1\) we also have
\(|1-\rho z|\ge\sqrt\rho\,|1-z|\) by squaring.

The discriminant of the minimal polynomial of \(\beta\) is a nonzero
integer, so \(\sum_{i\ne j}\log|y_i-y_j|\ge0\).
Use the preceding inequalities off the diagonal, and
\(|1-\rho|w_i|^2|\ge1-\rho\) on the diagonal. Expanding the logarithm
and using \(\sum_i\log L_i=r h_\beta\) gives
\begin{align*}
 \sum_{j\ge1}\frac{\rho^j}{j}\left|\sum_i w_i^j\right|^2
   &=-\sum_{i,l}\log|1-\rho\overline w_i w_l|\\
   &\le r\log\frac1{1-\rho}-\frac{r(r-1)}2\log\rho
                         +2r(r-1)h_\beta.
\end{align*}
Keep the first term, take \(\rho=1-1/r\), and use
\(-\log(1-1/r)\le1/(r-1)\). After division by \(\rho r^2\) the
bound is \((\log r+1/2)/(r-1)+2h_\beta\), which implies
\eqref{eq:fold}.
\end{proof}

\begin{lemma}\label{lem:independent}
If \(Nh\le a_k^*\), the columns \((z_i^e)_{i=1}^d\) for any \(k\)
distinct integers \(e\in[0,N]\) are linearly independent over \(\C\).
\end{lemma}
\begin{proof}
If \(d>N\) (a case needed only in Section~\ref{sec:mod}), independence
follows since a nonzero polynomial of degree at most \(N\) cannot vanish
at all \(d\) distinct conjugates.
Assume \(d\le N\), and put \(R_k=128k^2l_k\).
For a positive exponent difference \(b\), let \(E=\Q(\alpha^b)\),
\(r=[E:\Q]\), \(u=d/r\), and
\(\gamma=N_{\Q(\alpha)/E}(\alpha)\).
Then \(\gamma^b=(\alpha^b)^u\), so \(\gamma\) is a nonzero nontorsion
algebraic integer of height \(uh\) and degree \(q\le r\).
Thus its minimal polynomial has logarithmic measure
\(quh\le dh\le Nh\le a_k^*\).
If \(q=1\) this contradicts the lower bound \(\log 2\).
If \(2\le q\le r<R_k\), \eqref{eq:vo} gives
\[
 quh>\frac{2}{\log^3(3R_k)}
     \ge\frac{2}{(6l_k)^3}\ge\frac{1}{864 k^2}>a_k^* .
\]
Here \(\log(3R_k)<(7+3l_k)\log 2\le6l_k\), and
\(l_k^3\le2^{2l_k-1}<8k^2\), since the first inequality follows
by induction from \(l_k=2\) using \((3/2)^3<4\).
Consequently \([\Q(\alpha^b):\Q]\ge R_k\) for every positive difference
\(b\) of the chosen exponents.
Divide row \(i\) of the evaluation matrix by
\(\max(1,|z_i|)^N\) and take the Gram matrix divided by \(d\).
For \(e<f\) the summand in its \((e,f)\) entry is
\(w(z_i^{f-e})\) times
\[
 \begin{cases}
 |z_i|^{2e},&|z_i|\le1,\\
 |z_i|^{-2(N-f)},&|z_i|>1.
 \end{cases}
\]
The nonzero integral norm gives \(\sum_i|\log|z_i||\le2dh\).
By \(1-e^{-u}\le u\) for \(u\ge0\), the error in replacing the
entry by the average of \(w(z_i^{f-e})\) is at most \(4Nh\).
The diagonal differs from one by at most the same amount.

By equal fibre sizes and Lemma~\ref{lem:fold}, applied with
\(r\ge R_k\) and \(h_\beta=bh\le Nh\), the squared modulus of the
average is at most the following quantity; here we use that
\((1+\log r)/r\) decreases and that \(1+\log R_k<\log(3R_k)\le6l_k\):
\[
      \frac{2(1+\log R_k)}{R_k}+4Nh
      \le\left(\frac{12}{128}+\frac4{1024}\right)k^{-2}
      <\frac1{9k^2}.
\]
Every entry differs from the identity by less than
\(1/(2k)\), since \(1/(3k)+1/(256k^2)<1/(2k)\).
Strict diagonal dominance proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:div}, part 1]
Shift the multiple to have least exponent zero. Its coefficients
give a nontrivial relation among the columns indexed by its exponents
on the conjugates of any root of \(P\). Thus
Lemma~\ref{lem:independent} gives \(Nh>a_k^*\) for a root of each
irreducible factor.
Multiply by the corresponding degrees and sum with multiplicity.
\end{proof}

For example, for a monic unit of span \(N\) whose nontorsion part
has degree \(\theta N>0\), the first bound gives \(m>\theta/(1024k^2)\).
This loses the factor \(\theta\), which can be arbitrarily small
when cyclotomic factors are present.

\section{A sparse relation modulo a prime}\label{sec:mod}

We keep the notation of Theorem~\ref{thm:div}, part 2. The bound
\(N\le Cd\) is used only at the very end; until then \(N/d\) is
arbitrary. Set
\begin{equation}\label{eq:modparams}
 \begin{split}
 \eta&=\delta/2,\qquad z=\ceil{\log_2(16s/\eta)},\qquad
 q=\ceil{8sz/\eta},\\
 T&=\ceil{2s(q+1)/\eta},\qquad K_0=(T+1)^s .
 \end{split}
\end{equation}
We shall prove
\begin{equation}\label{eq:mod}
                 m(P)>\frac{\delta d}{2TN}a_{K_0}^*
                     =\frac{\delta d}{2048 T N K_0^2} .
\end{equation}
Thus \(c(s,\delta,C)=\delta/(2048 T C K_0^2)\) works if \(N\le Cd\).
At fixed \(\delta,C\) its reciprocal is \(\exp(O(s\log(s+1)))\).

There are close precedents for special congruences. Borwein,
Dobrowolski and Mossinghoff \cite{BDM} treat polynomials with odd
coefficients and related divisibility conditions. Degree-weighted
divisor bounds for congruence classes and root-height bounds for odd
polynomials appear in Dubickas and Mossinghoff \cite[Theorem~2.2]{DM}
and Garza et al.\ \cite[Theorem~1]{GIMPW}. For the special tests
\(X^n-1\), Silverman's local estimate \cite[Theorem~2.1]{Sil} already
gives a gap from sufficient divisibility of \(\alpha^n-1\) on
conjugates.
We allow an arbitrary support \(S=\supp A\) of size at most \(s\).
The main device is a triangular change of basis indexed by a sumset
of \(S\). It extracts divisibility without paying for the sizes of
the lifted coefficients at infinity.

\subsection{Counting multiplicities}
Choose any integer lift of \(A\) on the same support and keep the
notation \(A\) for it. Fix a valuation \(v\) over \(p\) on a splitting
field of \(P\), normalized by \(v(p)=1\), and put \(v(0)=+\infty\).
For the roots \(\alpha_i\) of \(P\), counted with multiplicity, set
\(\tau_i=\min(1,v(A(\alpha_i)))\).

\begin{lemma}\label{lem:cap}
One has
\[
                  \sum_{i=1}^d\tau_i\ge\deg\gcd(\bar P,\bar A).
\]
\end{lemma}
\begin{proof}
Let \(C_P\) be multiplication by \(X\) on the power basis modulo \(P\),
using column vectors. The reduction of \(A(C_P)\) has rank
\(r_0=d-\deg\gcd(\bar P,\bar A)\), since its kernel consists of the
multiples of \(\bar P/\gcd(\bar P,\bar A)\) modulo \(\bar P\).
Integral row reduction over \(\Z_p\) gives \(d-r_0\) rows divisible
by \(p\). Thus all \(j\)-minors are divisible by
\(p^{(j-r_0)_+}\), also before reduction by Cauchy--Binet, where
\(x_+=\max(x,0)\).

The \(j\)-th exterior power divided by this power of \(p\) has integral
entries, so its eigenvalues are integral at \(v\). By triangularization
the original exterior eigenvalues are products of \(j\) eigenvalues
\(A(\alpha_i)\) at distinct indices, without any separability
requirement on \(P\). Take precisely the \(j\) indices with valuation
less than one. Their valuations sum to at least \((j-r_0)_+\), and
the others contribute \(d-j\) to the capped sum. This proves the
claim, including \(j=0\).
\end{proof}

Factor \(P\) over \(\Q\) with repetitions. Select the factors for
which the mean \(\bar\tau\) on their conjugates is at least \(\eta\).
Their total degree \(D_*\) satisfies
\(\delta d\le D_*+\eta(d-D_*)\), so \(D_*\ge\delta d/2\). Fix such
a factor and let \(h\) be the height of one of its roots.

\subsection{Integral columns}
Write \(K=|TS|\), so \(T+1\le K\le K_0\), using \(0,N\in S\)
for the lower bound and counting multiplicity vectors for the upper
one. The sets
\[
         B_j=jN+(T-j)S\qquad(0\le j\le q)
\]
are nested decreasing, starting at \(TS\). For \(e\in TS\) let
\(j_e\) be its largest level of membership. Replace each monomial
column by
\[
                  X^e\ \longmapsto\ X^{e-j_eN}A(X)^{j_e}.
\]
All exponents stay in \(TS\) and the coefficient of the top power
\(X^e\) is a \(p\)-unit. The transformation is triangular. Its
average deficit in the power of \(A\) is
\begin{equation}\label{eq:loss}
 E=\frac1K\sum_e(q-j_e)
          =\sum_{j=1}^q\left(1-\frac{|(T-j)S|}{K}\right).
\end{equation}

Evaluate the original columns at the conjugates of the selected root.
If their rank is less than \(K\), Lemma~\ref{lem:independent} gives
\(TN h>a_K^*\ge a_{K_0}^*\). Otherwise take a nonzero maximal minor
\(\Delta\) on rows \(I\). The transformation changes its determinant
by a \(p\)-unit. Each permutation term now has valuation at least
\[
                  q\sum_{i\in I}\tau_i-KE,
\]
since \(j_e\tau_i\ge q\tau_i-(q-j_e)\) and all roots are integral.
The same bound applies at the fixed place to each Galois translate,
using its own translated row set.

Let \(\Gamma\) be the Galois group of the splitting field and
\(B_\Delta=\prod_{\sigma\in\Gamma}\sigma\Delta\), a nonzero rational
integer. By transitivity, each fixed row samples all conjugates
equally often. At infinity use the original rows, whose Euclidean
norms are at most \(\sqrt K\max(1,|\alpha_i|)^{TN}\).
Hadamard's inequality and the local bound give
\[
 \frac{v(B_\Delta)}{|\Gamma|}\ge K(q\bar\tau-E),\qquad
 \frac{\log|B_\Delta|}{|\Gamma|}\le K(\tfrac12\log K+TN h).
\]
Thus full rank forces
\begin{equation}\label{eq:norm}
              TN h+\tfrac12\log K\ge(q\bar\tau-E)\log p.
\end{equation}
The argument uses only the average of \(\tau\) over the conjugates in
each row, not the individual values.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:div}]
Since \(T\ge2q\), Lemma~\ref{lem:growth} at successive levels gives
\[
 1-\frac{|(T-j)S|}{K}\le
       \sum_{i=0}^{j-1}\frac{s-1}{T-i+s-1}\le\frac{2sj}{T}.
\]
By \eqref{eq:loss}, \(E\le sq(q+1)/T\le q\eta/2\).
Put \(x=s/\eta\ge4\). Then \(q\le8xz+1\) and
\(T+1\le16x^2z+4x+2\le32x^2z\). As \(x\le2^{z-4}\) and
\(z\le2^z\), we get \(\log_2 K\le3sz\). Now \(q\eta\ge8sz\),
so \eqref{eq:norm} yields
\[
                 TN h\ge(5sz/2)\log2>a_{K_0}^*.
\]
The deficient-rank case gave the same strict conclusion. Sum over
the selected factors with their degrees and multiplicities to obtain
\eqref{eq:mod}.
\end{proof}

In particular, suppose there were fixed \(s,\delta,C\) and
\(\epsilon>0\) for which every monic irreducible integral polynomial
with \(0<m(P)<\epsilon\) admitted such a test with \(N\le Cd\).
Then every positive logarithmic measure of an integral polynomial
would be at least \(\min\{\epsilon,c(s,\delta,C),\log2\}\).
Indeed a nonunit leading coefficient already gives \(\log2\), and
otherwise one can take a positive-measure irreducible factor after
removing monomials. Specialization extends this implication to all
finite ranks. We do not know whether the hypothesis holds.

\subsection{A test using only traces}
With \(s_j=s_j(P)=\Tr(C_P^j)\) define the Hankel matrices modulo \(p\)
\[
 H=(s_{u+v})_{0\le u,v<d},\qquad
 H_A=\left(\sum_e A_e s_{u+v+e}\right)_{0\le u,v<d}.
\]
The trace pairing in the quotient algebra gives \(H_A=H A(C_P)\).
It follows that
\begin{equation}\label{eq:hankel}
       \rank H-\rank H_A\le\deg\gcd(\bar P,\bar A).
\end{equation}
Thus a rank drop of \(\delta d\) suffices. When \(\bar P\) is
squarefree the Vandermonde matrix on its roots is invertible, so
\(H\) is invertible and equality holds. With repeated factors the
drop can be strictly smaller. For \(P=X^2+3\) modulo two the trace
matrix vanishes. The class of \(X+1\) is nonzero and nilpotent in
\(\F_2[X]/((X+1)^2)\), whereas \(1+X+X^2\) is a unit. Both give
\(H_A=0\). In particular \(d-\rank H_A\) can give a false positive.

\subsection{Examples of the modular hypothesis}
If \(p\mid P(0)\) we already have \(m(P)\ge\log|P(0)|\ge\log p\).
In the following examples assume \(p\nmid P(0)\). Then \(X\) is a unit modulo \(\bar P\), so we can remove
an initial monomial from a test without changing its gcd. A sparse
reduction allows \(A=\bar P\). More generally, if the coefficients
are periodic modulo \(p\) with bounded period \(t\) on a bounded
number of intervals, apart from boundedly many exceptions, take
\(A=(1-X^t)\bar P\). There are at most \(O(t)\) surviving terms per
boundary and two per exception. This includes the constant and
parity-dependent interior congruences studied by Jha and Thangadurai
\cite[Theorems 1.1 and 1.3]{JT}. The proviso on the constant term
matters. For \(P=X^d+2\) modulo two, removing \(X^d\) from the sparse
multiple destroys the gcd.

The next example distinguishes sparse tests from tests by \(X^m-1\)
at the same prime. For \(n>0\) divisible by six put
\[
           f_n=X^{2n}+X^{2n-1}+X^n+X+1\in\F_2[X].
\]
This polynomial is squarefree. Its derivative is
\((X^{n-1}+1)^2\), and at \(x^{n-1}=1\) its value is
\(x^2+x+1\ne0\), since \(3\nmid n-1\). For every \(m>0\),
\begin{equation}\label{eq:binomial}
            \deg\gcd(f_n,X^m-1)\le4\ceil{\sqrt m}.
\end{equation}
Indeed let \(B=\ceil{\sqrt m}\). Two of the residues
\(0,n,\ldots,Bn\) lie in the same one of \(B\) equal half-open
intervals in \([0,m)\). Hence \(an\equiv c\pmod m\) with
\(1\le a\le B\), \(|c|\le B\). At a common root put \(y=x^n\).
Then
\[
      (x+1)y^2+xy+x(x+1)=0,\qquad x^{(-c)_+}y^a=x^{c_+}.
\]
The resultant in \(y\) has degree at most \(2a+2|c|\) in \(x\)
and is nonzero. At \(x=1\) the second equation is monic with
nonzero constant term and the first reduces to \(y=0\), so the
resultant is nonzero there even with the degree drop. Squarefreeness
proves \eqref{eq:binomial}. Thus no \(m=O(n)\) captures a positive
fraction as \(n\to\infty\).

Dense monic irreducible reciprocal lifts exist. Prescribe the
reduction \((X-1)^{2n}\) modulo three on the symmetric coefficient
pairs and the middle coefficient, with parities given by \(f_n\).
Take all pairs nonzero. Choose the central coefficient modulo nine
so that \(P(1)\) is divisible by three but not nine, keep its parity
and arrange \(|P(1)|>2^{2n}\) by adding a multiple of eighteen.
Then \(P(X+1)\) is Eisenstein at three, and the value at one excludes
a torsion root by irreducibility, since a product of \(2n\) distances
from one to the unit circle is at most \(2^{2n}\).

\section{Initial traces and a signed norm inequality}\label{sec:traces}

The matrices in \eqref{eq:hankel} can involve traces well beyond the
degree. We first determine exactly which finite integer prefixes
can be reproduced by polynomials of measure one. For background on
the Dold congruences \eqref{eq:dold}, see Byszewski, Graff and Ward
\cite{BGW}.

\begin{proof}[Proof of the completion assertion of Theorem~\ref{thm:traces}]
For an integral characteristic polynomial write
\[
                   \det(I-XC)=\prod_{j\ge1}(1-X^j)^{b_j}
                      \quad\text{in }\Z[[X]] .
\]
The exponents \(b_j\) are integers. After division by the factors
through \(j-1\), take \(b_j\) to be the negative of the coefficient
of \(X^j\) in the quotient. Applying \(-X\,d\log/dX\) gives
\(s_n=\sum_{j\mid n} j b_j\). M\"obius inversion gives
\eqref{eq:dold}. In particular \(s_{p^a}\equiv s_{p^{a-1}}\pmod{p^a}\)
for every prime power in the prefix.

Conversely let \(b_j=j^{-1}\sum_{e\mid j}\mu(j/e)s_e\) be integral
for \(1\le j\le w\). For each negative unit of \(b_j\) use a factor
\(\Phi_p(X^j)\), and for each positive unit use \(\Phi_{pq}(X^j)\).
Use distinct fresh primes greater than \(\max(3,w)\) for every
occurrence. Here \(\Phi_a\) denotes the \(a\)-th cyclotomic
polynomial. For each primitive \(a\)-th root \(\omega\), summing
\(n\)-th powers over the solutions of \(x^j=\omega\) gives zero
unless \(j\mid n\), in which case it gives \(j\omega^{n/j}\).
For \(n\le w\) the latter exponent is prime to \(a\). The primitive
root sums for \(a=p,pq\) are \(-1,1\), respectively. Thus these
factors supply exactly the required traces.

The orders in a factor \(\Phi_a(X^j)\) are \(a h\) for \(h\mid j\),
since \((a,j)=1\). Each block is squarefree of even degree, has no
real roots and is disjoint from all others by its large primes.
It remains to raise the degree by any sufficiently large even amount
\(2D\) without changing the prescribed traces. Write \(u+v=D\), with
\(u,v>w\), \(3\nmid u\) and neither \(u\) nor \(v\) divisible by a
used prime. Indeed, avoid \(0,D\) for \(u\) modulo each such prime
and take \(u\equiv1\pmod3\). The Chinese remainder theorem gives a
class modulo a fixed modulus, and \([w+1,D-w-1]\) contains a
representative for every sufficiently large \(D\).

Append
\[
                     X^{2u}+1,\qquad X^{2v}+X^v+1 .
\]
The first has no root of order divisible by three, the second only
such roots. Both are squarefree, have no real roots and avoid every
prime used in the previous blocks. Their first \(w\) traces vanish
by Newton's identities. This proves the assertion in every sufficiently
large even degree.
\end{proof}

For instance, the prefix \((1,-1,4)\) gives
\((b_1,b_2,b_3)=(1,-1,1)\). Taking \(u=4\) and \(v=6\) gives the
degree \(640\) example
\[
 \Phi_{35}(X)\Phi_{11}(X^2)\Phi_{221}(X^3)
                       (X^8+1)(X^{12}+X^6+1).
\]
The eight cyclotomic orders are \(9,11,16,18,22,35,221,663\).
Changing the third trace to five would violate \(3\mid s_3-s_1\).

At fixed degree \(2n\), the first \(n\) traces recover a monic
reciprocal polynomial with constant term one. Newton's identities
determine the coefficients through the middle and reciprocity supplies
the rest. This length is necessary even for deciding whether \(M=1\)
in the squarefree class. The polynomials
\[
                   X^{2n}+1,\qquad X^{2n}-3X^n+1
\]
have the same first \(n-1\) traces and \(n\)-th traces \(0,3n\).
Their measures are \(1\) and \((3+\sqrt5)/2\), respectively.

\subsection{The contribution of the real pair}
A Salem number \(\beta>1\) has conjugates \(\beta^{-1}\) and at
least one pair on the unit circle, all remaining conjugates being on
that circle. The real pair can make a trace form negative, even for
a test that is nonnegative on the circle.

\begin{proposition}\label{prop:signed}
Let \(P\) be a Salem minimal polynomial of degree \(2r\). Suppose
\(A=\sum_i a_i X^i\in\Z[X]\) satisfies
\(A(\beta)A(\beta^{-1})=-b<0\), and put
\[
                   W=\frac12\sum_{i,j}a_i a_j s_{|i-j|}(P).
\]
Then \(W+b>0\) and
\begin{equation}\label{eq:toeplitz}
 \begin{split}
 b(W+b)^{r-1}
   &\ge (r-1)^{r-1}|\Res(P,A)|\\
   &\ge (r-1)^{r-1}\prod_p p^{\deg\gcd(\bar P,\bar A)} .
 \end{split}
\end{equation}
\end{proposition}
\begin{proof}
By reciprocal pairing,
\(W=\tfrac12\sum_{P(\lambda)=0}A(\lambda)A(\lambda^{-1})\).
Each unit pair contributes \(x_i=|A(\zeta_i)|^2>0\), since a common
root would force \(P\mid A\). The real pair contributes \(-b\).
Hence \(W+b=\sum x_i\) and \(b\prod x_i=|\Res(P,A)|\).
Apply the arithmetic-geometric mean inequality. The determinant of
\(A(C_P)\) is the resultant, so the full-size minor divisibility in
Lemma~\ref{lem:cap} gives the second inequality, also if
\(\bar A=0\). Only primes dividing the resultant contribute.
\end{proof}

For an integer \(j\ge1\), take \(A=1-X^j\); then \(W=2r-s_j\) and
\(b=\beta^j+\beta^{-j}-2\). If \(s_j\ge2r\), then
\(\beta^j>b\ge(r-1)^{1-1/r}\). For \(r\ge3\) and \(C>0\), an index
\(j\le C\log(r-1)\) with such a crossing therefore gives
\(\log\beta>2/(3C)\). The sign issue already occurs for \(H_{10}\)
in \eqref{eq:five}. Newton's identities give \(s_{13}=12\) and
\(W=-2\), with \(\Res(H_{10},1-X^{13})=-1\).

\section{A rational reciprocal family}\label{sec:capacity}

We prove the remaining assertions of Theorem~\ref{thm:traces}.
The capacity of unions of radial segments in this problem was studied
by van Ittersum, Ringeling and Zudilin \cite{IRZ}. In our construction
both endpoints \(z^2,z^4\) come from the same root \(z\), and the
first \(w\) traces agree exactly with those of \(X^d+1\).

\subsection{Roots and traces}
For an integer \(t\ge4\) put
\[
 \begin{gathered}
 w=\lfloor t/2\rfloor,\qquad N=4096t^2+1,\qquad
 \beta=1+1/t,\qquad c=N^{-2},\\
 b=(\beta-1)(\beta^w-\beta^{-w-1}),\\
 R=(X-1)(X^{2w+1}-1)-bX^{w+1},\qquad
 Q=\frac{X^N-1}{X-1}-cX^{(N-1)/2}.
 \end{gathered}
\]
Let \(F=RQ\). Both factors are monic reciprocal of constant term one.
Their degrees give \(d=N+2w+1\).

By substitution \(R(\beta)=R(\beta^{-1})=0\). We have
\(0<b<2/t<4/(2w+1)\), since \(\beta^w\le e^{1/2}<2\).
On the circle,
\[
 e^{-i(w+1)\theta}R(e^{i\theta})
       =-4\sin((2w+1)\theta/2)\sin(\theta/2)-b.
\]
At \(\theta=(2j+1)\pi/(2w+1)\), \(0\le j\le w\), the product
before subtraction has alternating signs and magnitude at least
\(4/(2w+1)\) by the chord bound for sine. The \(w\) intervening roots
on the upper semicircle, their conjugates and the two real roots
exhaust the degree.

For \(Q\) the centered expression is
\(\sin(N\theta/2)/\sin(\theta/2)-c\).
At the endpoints \(2\pi j/N\pm4c/N\), \(1\le j<N\), it has opposite
signs since \(\sin(2c)>c\). These disjoint intervals give all \(N-1\)
roots. Thus each factor has simple roots, and a torsion root would
make the corresponding proper fraction \(b\) or \(c\) an algebraic
integer, which is impossible.

To check disjointness, note that
\begin{equation}\label{eq:b}
 b=\frac{(t+1)^{2w+1}-t^{2w+1}}{t^{w+1}(t+1)^{w+1}}
\end{equation}
is in lowest terms. A root of \(Q\) and its inverse are integral
over \(\Z[1/N]\). If it were also a root of \(R\), the corresponding
Laurent expression for \(b\) would put \(b\) in \(\Z[1/N]\) by
integral closedness, contrary to \((t,N)=1\). Thus \(M(F)=\beta\).

The unperturbed product is \((X^{2w+1}-1)(X^N-1)\).
The change in \(Q\) first affects the coefficient at distance
\((N-1)/2>w+1\) from the top. The first change from \(R\) contributes
\(-b\) at distance \(w+1\). Hence
\[
                s_1=\cdots=s_w=0,\qquad s_{w+1}=(w+1)b .
\]
By \eqref{eq:b} the reduced denominator of \(b\) is divisible by
\(t^{w+1}>w+1\). Thus \(s_{w+1}\) fails integrality. All Dold
congruences and trace forms confined to the prefix, including the
degree \(s_0\), agree with those for \(X^d+1\).

\subsection{Positive energy}
Write \(I(\mu,\nu)=\iint\log|z-\zeta|\dd\mu(z)\dd\nu(\zeta)\) and
\(I(\mu)=I(\mu,\mu)\). With this sign convention the supremum of
\(I(\mu)\) over probabilities on a compact set is its log capacity.
We exhibit a probability of positive energy using just the squared
endpoints.

Since \(N\) is odd, squaring permutes the reference grid of \(N\)-th
roots of unity. The squares of the roots of \(Q\), together with
\(u_0=1\) from the positive real segment, give directions \(u_j\)
which can be indexed so that their angular displacements from
\(\omega_j=e^{2\pi i j/N}\) are at most \(8/N^3\).
Let \(\mu\) distribute mass \(1/N\) uniformly in radius on each
\([1-1/N,1]u_j\). Let \(\nu\) be uniform on
\([1+1/t,1+2/t]\), contained in the segment to \(\beta^2\).
Let \(\sigma\) be the normalized restriction of \(\mu\) to the first
\(l=\lfloor N/(8t)\rfloor\) directions, indexed from zero.

For different indices of cyclic distance \(h\) let
\(D_{ij}=|\omega_i-\omega_j|\ge4h/N\).
Each chord changes by at most \(16/N^3\), a relative error at most
\(4/N^2\). For radii \(r,s\in[1-1/N,1]\) we have
\[
       |ru_i-su_j|^2=rs|u_i-u_j|^2+(r-s)^2 .
\]
Consequently
\begin{equation}\label{eq:chords}
  -\frac3N\le \log\frac{|ru_i-su_j|}{D_{ij}}
            \le\frac4{N^2}+\frac1{32h^2}.
\end{equation}
For the lower bound use the ratio
\((1-1/N)(1-4/N^2)\) and
\(1/(N-1)+4/(N^2-4)<3/N\). For the upper bound the squared ratio
is at most \((1+4/N^2)^2+1/(16h^2)\).

The energy of a uniform interval of length \(a\) is
\(\log a-3/2\) by integration. In a fixed row \(i\), integrate over
both radii. The diagonal contribution before averaging is
\(-\log N-3/2\), and \(\sum_{j\ne i}\log D_{ij}=\log N\)
by differentiation of \(X^N-1\). The row sum is therefore greater
than \(-5\) and at most
\(-3/2+4/N+1/8<0\), using \(\sum_{h\ge1}h^{-2}\le2\)
and at most two indices per distance. Averaging over all rows or
over the selected ones yields
\begin{equation}\label{eq:row}
                         I(\mu)\ge-5/N,\qquad I(\mu,\sigma)\le0.
\end{equation}

For \(x\) in the outer interval and fixed inner radius \(r\), the
average over unperturbed directions equals
\(N^{-1}\log(x^N-r^N)\ge\log x-(\log2)/N\), since \(x^N\ge2\).
Along the angular perturbation the distance stays at least \(1/t\),
so the change in log distance is at most \(8t/N^3\). Hence
\[
               I(\mu,\nu)\ge\frac1{t+1}-\frac1N-\frac{8t}{N^3}
                                  \ge\frac1{3t}.
\]

Among the \(l\) directions of \(\sigma\), distances for distinct
indices are at least \(2h/N\) by \eqref{eq:chords}. In each row the
\(j\)-th other index in order of cyclic distance has distance in
indices at least \(j/2\). Including the integrated diagonal gives
\begin{align*}
 I(\sigma)&\ge-\log N+\frac{\log((l-1)!)-3/2}{l}\\
           &\ge\log(l/N)-3\ge-\log(16t)-3,
\end{align*}
by \(\log((l-1)!)\ge l\log l-l+1-\log l\) and \(l\ge N/(16t)\).
The angle from the real axis is at most \(\pi/(4t)+8/N^3\).
Each distance from this part to the outer interval is bounded above by
\(2/t+1/N+\pi/(4t)+8/N^3<4/t\). Thus
\[
 I(\nu-\sigma)\ge-\log t-\tfrac32-\log(16t)-3-2\log(4/t)
                   =-\tfrac92-8\log2>-12 .
\]
The upper distance bound is used here because the cross term has
negative sign.

Finally set \(\eps=1/(64t)\le l/N\). Removing \(\eps\sigma\) from
\(\mu\) leaves a nonnegative measure. Adding \(\eps\nu\) restores
mass one. The preceding estimates give
\[
  I\bigl(\mu+\eps(\nu-\sigma)\bigr)
     \ge-\frac5N+\frac{2\eps}{3t}-12\eps^2
     >\frac{77}{12288t^2}>0 .
\]
This proves \(\caplog\cK(F)>1\).

\subsection{The converse scale}
We include the specialization of Ma's radial estimate
\cite[Lemma~1]{Ma}. Let \(K\) be a union of radial segments with
endpoint log radii \(b_i\). Scale by \(e^u\), adjoin the closed unit
disk and add the segments successively. Renggli's inequality
\cite{Ren} states
\[
 \caplog(A\cup B)\caplog(A\cap B)\le\caplog(A)\caplog(B).
\]
At each step take \(B\) to be the disk together with the next segment,
so the intersection contains the disk. The disk with one radial slit
to \(e^v\), \(v\ge0\), has capacity \(\cosh^2(v/2)\). Indeed, after
rotation \(z+1/z\) maps the exterior conformally onto the exterior
of \([-2,e^v+e^{-v}]\), preserving the normalization at infinity,
and the interval has capacity one quarter of its length. Thus
\[
 \log\caplog K+u\le\sum_i2\log\cosh((u+b_i)_+/2)
                     \le\tfrac14\sum_i(u+b_i)_+^2 .
\]
The last inequality is strict if some term is positive, by
\(\tanh x<x\) for \(x>0\).

For \(K=\cK(F)\) with capacity at least one put \(u=1/d\) and
\(h=\log\beta>0\). Only two of the \(2d\) log radii are positive,
namely \(2h,4h\). Replacing negative ones by zero gives
\[
                4<2+12h+20dh^2 .
\]
For \(d\ge4\), \(h\le1/(5\sqrt d)\) would bound the right hand
side by \(2+6/5+4/5=4\). This proves the final assertion of
Theorem~\ref{thm:traces}. The constructed examples attain the
order \(d^{-1/2}\) since \(1/(t+1)\le\log(1+1/t)\le1/t\).

For a genuine Salem minimal polynomial the capacity hypothesis follows
from Dimitrov's construction \cite[Proposition~2.2, Corollary~5 and
the proof of Theorem~1]{Dim}. In this case the conjugates remain
distinct on squaring, since the unique largest-modulus conjugate has a
singleton fibre and all fibres have equal size. The function
\[
             \left(\prod_{P(z)=0}(1-z^2/X)(1-z^4/X)\right)^{1/2},
\]
taken with value one at infinity, has an integral expansion in \(1/X\)
and continues off \(\cK(P)\). Capacity below one would force
rationality by Bertrandias's criterion as used there. The radicand
has a simple zero at \(\beta^4\), unique at the largest radius,
excluding a rational square. The rational examples above
fail integrality already at the trace immediately following the
prescribed window.

\subsection*{Formal verification}
Sixteen declarations in Lean 4.34.1 with Mathlib \texttt{v4.34.1}
(81 source files in \texttt{lean/}, 8,749 lines, no \texttt{sorry})
formalize the main bounds of Theorems~\ref{thm:gap}--\ref{thm:traces}:
\begin{center}
\small\begin{tabular}{ll}
\texttt{weighted\_\allowbreak word\_\allowbreak deletion} &
  \texttt{block\_\allowbreak cutting\_\allowbreak distribution\_\allowbreak bound}\\
\texttt{small\_\allowbreak value\_\allowbreak exponent} &
  \texttt{log\_\allowbreak measure\_\allowbreak comparison}\\
\texttt{boyd\_\allowbreak lawton\_\allowbreak rate} &
  \texttt{short\_\allowbreak relation\_\allowbreak lift}\\
\texttt{sparse\_\allowbreak mahler\_\allowbreak cubic\_\allowbreak bound} &
  \texttt{sparse\_\allowbreak mahler\_\allowbreak voutier\_\allowbreak bound}\\
\texttt{sparse\_\allowbreak mahler\_\allowbreak dimension\_\allowbreak bound} &
  \texttt{nontorsion\_\allowbreak specialization}\\
\texttt{divisor\_\allowbreak sparse\_\allowbreak multiple\_\allowbreak bound} &
  \texttt{modular\_\allowbreak sparse\_\allowbreak congruence\_\allowbreak bound}\\
\texttt{trace\_\allowbreak dold\_\allowbreak completion} &
  \texttt{trace\_\allowbreak dold\_\allowbreak polynomial}\\
\texttt{dold\_\allowbreak necessary\_\allowbreak for\_\allowbreak monic} &
  \texttt{radial\_\allowbreak capacity\_\allowbreak converse}
\end{tabular}
\end{center}
All sixteen declarations live in the namespace \texttt{SparseMahler}
and are type-checked in \texttt{CheckAxioms.lean} against their
separately stated specifications. The two classical external bounds
used as inputs---Voutier's degree estimate \cite{Vo}
(\texttt{VoutierBound}) and the finite-stabilizer case of Amoroso's
hypersurface estimate \cite{Am} (\texttt{AmorosoBound})---are passed
as explicit \texttt{Prop} structure hypotheses rather than axioms.
In particular, \texttt{Cubic.lean} establishes
\texttt{sparse\_\allowbreak mahler\_\allowbreak cubic\_\allowbreak bound}
(\(m(F)>2^{-18}k^{-3}\)) directly from \texttt{VoutierBound} and
the distribution comparison by an iterative error-contraction descent,
without using \texttt{AmorosoBound}. The SHA-256 digest of the locked
specification file \texttt{SparseMahler/Spec.lean} is
\begin{center}
\small\texttt{11f37122a52beb735de6620754e8ae03e316ab0bb50548dadc8e16811327619e}
\end{center}
The axiom reports list only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound} for all sixteen
declarations, and \texttt{SparseMahler.Main} passes kernel replay
under \texttt{leanchecker}. The proofs are noncomputable.
The small-support summary in Section~\ref{sec:second}, the Hankel
trace test and modular examples in Section~\ref{sec:mod},
Proposition~\ref{prop:signed}, the rational reciprocal family of
Section~\ref{sec:capacity}, and the finite examples in the companion
script lie outside the Lean certificate.

\subsection*{Code Availability}
The accompanying file \texttt{verify\_certificates.py} uses only the
Python standard library. It checks selected numerical inequalities and
finite examples by exact arithmetic. These include all priority orders
for the convolution of \(1-X\) with its adjoint on groups of orders
five and six, a relative-norm fibre example for
Lemma~\ref{lem:independent}, the Hankel comparison for monic inputs of
degrees one through four and tests of degrees one and two with nonzero
endpoints over \(\F_2,\F_3\), the degree \(640\) trace completion and
five members of the rational family. The arguments for arbitrary
parameters are given in the text.

\subsection*{Use of generative AI}
The author used generative AI tools for mathematical exploration,
checking of proofs, editing of the manuscript, and preparation of the
companion verification code and Lean formalization. All arguments and
computations were checked by the author, who takes full responsibility
for the content of this paper.

\end{document}